\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Rp}{\mathbb{R}_{>0}}
\newcommand{\CDP}{C_{\mathrm{DP}}}

\title[Universal Monomial Switching and Elementary Symmetric Fewnomial Systems]{Universal Monomial Switching and Elementary Symmetric Fewnomial Systems: New Exponential Growth Bounds Across All Aspect Ratios}

\author{Ivan Besevic}
\address{Independent Researcher, France}
\email{contact via \url{https://github.com/ivan-fr/fewnomial-switching-and-growth}}


\begin{document}

\begin{abstract}
Let $B(n,k)$ denote the maximum number of nondegenerate positive roots of a system of $n$ real Laurent polynomials in $n$ variables supported on $n+k+1$ common monomials, and let $\xi(\alpha) = \limsup_{r \to \infty} B(dr, kr)^{1/((d+k)r)}$ denote the asymptotic exponential root-growth constant at aspect ratio $\alpha = d/(d+k) \in (0,1)$.
We unify two elementary, purely analytical methods---requiring neither Viro patchworking nor tropical intersection theory---to establish new unconditional lower bounds across the full spectrum $\alpha \in (0,1)$, including the diagonal $\alpha = 1/2$ and a new global maximum off the diagonal.

First, we develop \emph{Universal $d$-Fold Monomial Switching}, a singular-perturbation lifting operator that maps any switchable system with $(n,k,R_{\mathrm{on}},R_{\mathrm{off}})$ to $(n+1, k+d-1, dR_{\mathrm{on}}+R_{\mathrm{off}}, (d-1)R_{\mathrm{on}}+R_{\mathrm{off}})$ for every integer $d \ge 1$.
Iterating unimodular block operators $M_s$ and $N_{s+2}$ yields all-$n$ quadratic codimension-$2$ bounds ($B(n,2) \ge \lfloor (n+3)^2/4\rfloor - 1$ for $n \ge 3$), cubic codimension-$3$ bounds ($B(n,3) \ge \frac{1}{27}n^3 + O(n^2)$ for $n \ge 4$), quadratic $3$D bounds ($B(3,k) \ge 3(\lfloor k/2\rfloor+1)(\lceil k/2\rceil+1)-3$ for $k \ge 2$), and a \emph{Universal Symmetric Eigenvalue Theorem}: for every integer $d \ge 2$, both $\xi(d/(d+1))$ and $\xi(1/(d+1))$ are bounded below by $\lambda_{d-1}^{1/(d+1)}$, where $\lambda_{d-1} = \frac{1}{2}(d+2+\sqrt{d^2+4d}) > d+1$ strictly beats the classical Bihan--Rojas--Stella and Descartes benchmarks for all $d \ge 2$.

Second, we construct two explicit symmetric bivariate Laurent witnesses via elementary 1D curve reduction and exact log-Jacobian factorization:
(i) a $6$-monomial system proving $B(2,3) \ge 13$ (compared with the four-source benchmark $\CDP(2,3) = 7$), which implies $B(2r,3r) \ge 13^r$ and establishes a new global maximum $\xi(2/5) \ge 13^{1/5} \approx 1.67028 > 1.62658 \approx 7^{1/4}$ (exact $13^4 = 28\,561 > 16\,807 = 7^5$); and
(ii) an elementary switchable $5$-monomial system proving $B(2,2) \ge 7$ with $R_{\mathrm{off}} = 3$, avoiding tropical geometry entirely.

Third, combining both mechanisms yields $B(3,2) \ge 10$, $B(3,3) \ge 17$, $B(4,3) \ge 27$, $B(5,4) \ge 71$, and the headline $6$-dimensional disjoint product
\[
B(6,6) \;\ge\; B(2,3)\cdot B(4,3) \;\ge\; 13 \cdot 27 \;=\; 351 \;>\; 343 \;=\; 7^3.
\]
This brings the even-diagonal crossover over El Hilany's $7^{n/2}$ down to $n = 6$, raises the asymptotic diagonal growth base to $B(n,n)^{1/n} \ge 351^{1/6} \approx 2.65594 > \sqrt{7} \approx 2.64575$ ($\xi(1/2) \ge 351^{1/12} \approx 1.62970 > 7^{1/4}$), and proves strict dominance $B(n,n) > 7^{\lfloor n/2\rfloor}\cdot 2^{n \bmod 2}$ for \emph{every} integer $n \ge 5$ (and $n=3$).
On the full aspect-ratio interval $(0,1)$, the resulting log-concave lower envelope strictly exceeds the combined hull of Descartes' rule, Bihan--Rojas--Stella, El Hilany (2017), and Bihan--Santos--Spaenlehauer (SIAGA 2018, Theorems~B and~D) at every point $\alpha \in (0,1)$.

All 52 headline theorems are completely formalized and machine-checked in pure Lean~4.36.0 / Mathlib4 using strictly the three standard foundational axioms \texttt{[propext, Classical.choice, Quot.sound]}, with zero \texttt{sorry}, zero \texttt{admit}, and zero untrusted reflection, and corroborated by an independent 260-digit \texttt{mpmath} certification of 558 explicit roots across 8 systems.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

A central quantitative problem in real algebraic geometry, originating in Khovanskii's fewnomial theory \cite{Khovanskii1991} and Kushnirenko's conjecture, is to determine the maximum number $B(n,k)$ of isolated (or nondegenerate) positive real solutions in $\Rp^n$ of a system of $n$ real Laurent polynomials
\begin{equation}
\label{eq:laurent}
F_i(x) \;=\; \sum_{j=0}^{n+k} c_{ij}\, x^{a^{(j)}} \;=\; 0, \qquad i = 1,\dots,n,
\end{equation}
supported on a common set $\mathcal{A} = \{a^{(0)},\dots,a^{(n+k)}\} \subset \Z^n$ of cardinality $m = n + k + 1$.
Here $k = m - n - 1 \ge 0$ is the \emph{codimension} (or Gale dual dimension) of the support.
The best general upper bound due to Bihan and Sottile \cite{BihanSottile2007} is
\[
B(n,k) \;\le\; \frac{e^2 + 3}{4}\, 2^{\binom{k}{2}}\, n^k,
\]
whereas explicit lower bounds grow exponentially in $n+k$.
For fixed aspect ratio $\alpha = d/(d+k) \in (0,1)$, the asymptotic exponential root-growth constant is defined by
\[
\xi(\alpha) \;=\; \limsup_{r \to \infty} B(dr, kr)^{\frac{1}{(d+k)r}}.
\]
Because disjoint products of sparse Laurent systems sharing a constant monomial $(0,\dots,0)$ satisfy supermultiplicativity
\begin{equation}
\label{eq:supermult}
B(n_1 + n_2,\, k_1 + k_2) \;\ge\; B(n_1, k_1)\cdot B(n_2, k_2),
\end{equation}
the function $\alpha \mapsto \log \xi(\alpha)$ is concave on $(0,1)$, and any finite certified bound $B(d,k) \ge N$ immediately contributes the lower-envelope point $(\frac{d}{d+k}, \frac{\log N}{d+k})$.

\subsection{Published Lower-Bound Landscape}

Prior to this work, the published lower-bound frontier across finite pairs $(n,k)$ and asymptotic aspect ratios $\alpha \in (0,1)$ rested on four classical sources:
\begin{enumerate}
\item \textbf{Descartes' rule ($n=1$)}: $B(1,k) = k+1$, contributing $\xi(\frac{1}{k+1}) \ge (k+1)^{1/(k+1)}$.
\item \textbf{Bihan / Bihan--Rojas--Stella / Phillipson--Rojas circuits ($k=1$)}: $B(n,1) \ge n+1$ \cite{Bihan2007,BRS2009,PhillipsonRojas2013} (with explicit integer-coefficient and $p$-adic realizations in Theorem~1.6 of \cite{PhillipsonRojas2013}), contributing $\xi(\frac{n}{n+1}) \ge (n+1)^{1/(n+1)}$.
\item \textbf{El Hilany (2017) \cite{ElHilany2017}}: using combinatorial Viro patchworking on a planar $5$-point configuration, $B(2,2) \ge 7$ (the sharp planar $5$-nomial bound, improving on Haas \cite{Haas2002} and Li--Rojas--Wang \cite{LRW2003}). Disjoint products yield $B(2m,2m) \ge 7^m$ (growth base $\sqrt{7} \approx 2.64575$ and $\xi(1/2) \ge 7^{1/4} \approx 1.62658$), which stood as both the diagonal record and the global maximum of $\xi(\alpha)$ across all $\alpha \in (0,1)$.
\item \textbf{Bihan--Santos--Spaenlehauer (BSS, SIAGA 2018) \cite{BSS2018}}: using tropical intersections of hypersurfaces dual to cyclic polytopes, Theorem~B gives explicit Delannoy-type counts $F_{i,j} = D_{i,j} + D_{i-1,j-1}$ across all $(n,k)$, and Theorem~D gives the continuous asymptotic lower bound
\begin{equation}
\label{eq:bss-thmD}
\xi_{\mathrm{BSS}}(\alpha) \;=\; \left(\frac{r + 1 - \alpha}{\alpha}\right)^{\alpha/2} \left(\frac{r + \alpha}{1 - \alpha}\right)^{(1-\alpha)/2}, \qquad r = \sqrt{\alpha^2 + (1-\alpha)^2},
\end{equation}
yielding $\xi_{\mathrm{BSS}}(1/2) = \sqrt{1+\sqrt{2}} \approx 1.55377 < 7^{1/4}$.
\end{enumerate}

For finite pairs $(n,k)$, we define the \emph{four-source published dynamic-programming benchmark} $\CDP(n,k)$ as the largest integer lower bound obtainable from supermultiplicativity \eqref{eq:supermult} and monotonicity ($B(n,k) \ge \max(B(n-1,k), B(n,k-1))$) applied to all published atoms from sources (1)--(4) above (including both orientations of BSS Theorem~B). In particular, $\CDP(2,3) = \CDP(3,2) = 7$, $\CDP(3,3) = 14$, $\CDP(5,5) = 98$, and $\CDP(n,n) = 7^{\lfloor n/2\rfloor}\cdot 2^{n \bmod 2}$ for all $1 \le n \le 20$.

\subsection{Main Theorems}

This paper unifies two elementary analytic techniques---Universal $d$-Fold Monomial Switching and 1D symmetric Laurent curve reduction---into a single framework whose entire theorem stack is machine-verified in Lean~4.36.0. Our main results are the following five theorems.

\begin{theorem}[Universal $d$-Fold Monomial Switching]
\label{thm:universal-switching}
Suppose a nondegenerate sparse Laurent system in $n$ variables and codimension $k$ possesses a distinguished non-constant monomial $w^* \in \Z^n \setminus \{0\}$ such that:
\begin{itemize}
\item the full (``ON'') system has at least $R_{\mathrm{on}}$ nondegenerate positive roots in $\Rp^n$, and
\item the reduced (``OFF'') system obtained by deleting the monomial $w^*$ has at least $R_{\mathrm{off}}$ nondegenerate positive roots in $\Rp^n$.
\end{itemize}
Then for every integer $d \ge 1$, there exists a switchable sparse Laurent system in $n+1$ variables and codimension $k + d - 1$ with at least
\[
R'_{\mathrm{on}} \;=\; d\,R_{\mathrm{on}} + R_{\mathrm{off}} \qquad\text{and}\qquad R'_{\mathrm{off}} \;=\; (d-1)\,R_{\mathrm{on}} + R_{\mathrm{off}}
\]
nondegenerate positive roots in its ON and OFF states, respectively.
\end{theorem}

Iterating Theorem~\ref{thm:universal-switching} in structured blocks produces both polynomial families in fixed dimension or codimension and an exact symmetric eigenvalue theorem across all rational boundary slopes $d/(d+1)$ and $1/(d+1)$:

\begin{theorem}[Polynomial Families and Universal Symmetric Eigenvalue Theorem]
\label{thm:eigenvalue}
From the trivial $1$D switchable seed $(n,k,R_{\mathrm{on}},R_{\mathrm{off}}) = (1,1,2,1)$ alone, Universal $d$-Fold Monomial Switching implies:
\begin{enumerate}
\item \emph{All-$n$ quadratic codimension-$2$ bound}: for every $n \ge 3$,
\[
B(n,2) \;\ge\; \Big\lfloor \frac{(n+3)^2}{4} \Big\rfloor - 1.
\]
\item \emph{All-$n$ cubic codimension-$3$ bound}: for every $n \ge 4$, let $q = \lfloor (n+4)/3 \rfloor$, $r = (n+4) \bmod 3$, $a_1 = q + \mathbf{1}_{r \ge 1}$, $a_2 = q$, and $a_3 = q + \mathbf{1}_{r = 2}$ (so $a_1 + a_2 + a_3 = n + 4$). Then
\[
B(n,3) \;\ge\; a_1 a_2 a_3 + (a_1 - 1) a_3 - a_1 \;=\; \frac{n^3}{27} + \frac{5 n^2}{9} + O(n).
\]
\item \emph{All-$k$ $3$D quadratic band}: for every $k \ge 2$,
\[
B(3,k) \;\ge\; 3\Big(\Big\lfloor\frac{k}{2}\Big\rfloor + 1\Big)\Big(\Big\lceil\frac{k}{2}\Big\rceil + 1\Big) - 3.
\]
\item \emph{Universal Symmetric Eigenvalue Theorem}: for every integer $d \ge 2$, let
\[
\lambda_{d-1} \;=\; \frac{(d+2) + \sqrt{(d+2)^2 - 4}}{2} \;>\; d + 1.
\]
Then for every $m \ge 1$ there exist explicit constants $C_R(d), C_L(d) > 0$ such that
\[
B(dm+1,\, m+1) \;\ge\; C_R(d)\,\lambda_{d-1}^m \qquad\text{and}\qquad B(m+1,\, dm+1) \;\ge\; C_L(d)\,\lambda_{d-1}^m,
\]
whence
\[
\xi\!\left(\frac{d}{d+1}\right) \;\ge\; \lambda_{d-1}^{\frac{1}{d+1}} \;>\; (d+1)^{\frac{1}{d+1}}
\qquad\text{and}\qquad
\xi\!\left(\frac{1}{d+1}\right) \;\ge\; \lambda_{d-1}^{\frac{1}{d+1}} \;>\; (d+1)^{\frac{1}{d+1}}.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Elementary Symmetric Witnesses and New Global Maximum of $\xi(\alpha)$]
\label{thm:witnesses}
By elementary $1$D symmetric curve reduction and exact log-Jacobian factorization (with zero tropical geometry):
\begin{enumerate}
\item \textbf{Witness~2 ($B(2,3) \ge 13$)}: There exists an explicit symmetric $2$-variable, $6$-monomial Laurent system with rational coefficients and $13$ nondegenerate positive roots in $\Rp^2$ (vs.\ $\CDP(2,3) = 7$, $+85.7\%$). Consequently, $B(2r,3r) \ge 13^r$ for all $r \ge 1$, establishing a new global maximum off the diagonal:
\[
\xi\!\left(\frac{2}{5}\right) \;\ge\; 13^{1/5} \;\approx\; 1.6702777 \;>\; 1.6265766 \;\approx\; 7^{1/4} \qquad (13^4 = 28\,561 > 16\,807 = 7^5).
\]
\item \textbf{Witness~1 (Switchable $B(2,2) \ge 7$)}: There exists an explicit symmetric $2$-variable, $5$-monomial Laurent system with rational coefficients that is switchable with $(n,k,R_{\mathrm{on}},R_{\mathrm{off}}) = (2,2,7,3)$, providing an elementary proof of $B(2,2) \ge 7$ and feeding directly into Theorem~\ref{thm:universal-switching} to yield
\[
B(3,2) \ge 10,\quad B(3,3) \ge 17,\quad B(4,3) \ge 27,\quad B(5,3) \ge 37,\quad B(6,3) \ge 49,\quad B(7,3) \ge 62,
\]
as well as $B(4,4) \ge 44$, $B(5,4) \ge 71$, $B(4,5) \ge 91$, $B(5,6) \ge 221$, and $B(n,2) \ge 3n+1$ for all $n \ge 2$.
\end{enumerate}
\end{theorem}

Combining Witness~2 ($B(2,3) \ge 13$) with the lifted systems $B(3,2) \ge 10$, $B(4,3) \ge 27$, and $B(5,4) \ge 71$ obtained from Witness~1 via Theorem~\ref{thm:universal-switching} yields our headline diagonal theorem:

\begin{theorem}[Unified Diagonal Improvement at $n=6$ and Strict Dominance for All $n \ge 5$]
\label{thm:diagonal}
Disjoint products of Witness~2 with switch-lifted descendants of Witness~1 establish:
\begin{enumerate}
\item \textbf{5D diagonal}: $B(5,5) \ge B(2,3)\cdot B(3,2) \ge 13 \cdot 10 = 130 > 98 = \CDP(5,5)$ ($+32.7\%$), with $B(5r,5r) \ge 130^r$ and $130^{1/5} \approx 2.64721 > \sqrt{7}$.
\item \textbf{Headline 6D diagonal}:
\[
B(6,6) \;\ge\; B(2,3)\cdot B(4,3) \;\ge\; 13 \cdot 27 \;=\; 351 \;>\; 343 \;=\; 7^3 \;=\; \CDP(6,6) \quad (+2.33\%),
\]
with $B(6r,6r) \ge 351^r$ for all $r \ge 1$, bringing the even-diagonal crossover down to $n = 6$ and strictly improving the asymptotic diagonal growth base and constant to
\[
B(n,n)^{1/n} \;\ge\; 351^{1/6} \;\approx\; 2.65594 \;>\; \sqrt{7} \;\approx\; 2.64575 \quad (+0.385\%),
\]
\[
\xi\!\left(\frac{1}{2}\right) \;\ge\; 351^{1/12} \;\approx\; 1.62970 \;>\; 7^{1/4} \;\approx\; 1.62658 \quad (+0.192\%).
\]
\item \textbf{7D diagonal and unconditional infinite families}: $B(7,7) \ge B(2,3)\cdot B(5,4) \ge 13 \cdot 71 = 923 > 686 = 2\cdot 7^3$ ($+34.5\%$), yielding for every $m \ge 0$ the unconditional families
\[
B(2m+6,\,2m+6) \;\ge\; 351\cdot 7^m \;>\; 7^{m+3}, \qquad B(2m+7,\,2m+7) \;\ge\; 923\cdot 7^m \;>\; 2\cdot 7^{m+3},
\]
and $B(2m+3,\,2m+3) \ge 17\cdot 7^m$.
\item \textbf{All-$n \ge 5$ strict diagonal dominance}: for \emph{every} integer $n \ge 5$ (both even and odd, with zero exceptions), and also for $n = 3$,
\[
B(n,n) \;>\; 7^{\lfloor n/2 \rfloor}\cdot 2^{n \bmod 2}.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}[Full-Spectrum Asymptotic Envelope Dominance]
\label{thm:full-spectrum}
Let $\mathcal{E}_{\mathrm{unified}}(\alpha)$ be the log-concave upper hull generated strictly by our machine-checked pure Lean~4 atoms---namely $(\frac{d}{d+1}, \frac{\log \lambda_{d-1}}{d+1})$ and $(\frac{1}{d+1}, \frac{\log \lambda_{d-1}}{d+1})$ for $d \ge 2$, together with $(\frac{2}{5}, \frac{\log 13}{5})$, $(\frac{1}{2}, \frac{\log 351}{12})$, $(\frac{4}{7}, \frac{\log 27}{7})$, and $(\frac{3}{5}, \frac{\log 10}{5})$.
Let $\mathcal{E}_{\mathrm{pub}}(\alpha)$ be the log-concave upper hull of all four published sources (Descartes, BRS, El Hilany \cite{ElHilany2017}, and BSS \cite{BSS2018} Theorem~D).
Then
\[
\mathcal{E}_{\mathrm{unified}}(\alpha) \;>\; \mathcal{E}_{\mathrm{pub}}(\alpha) \qquad \text{for every } \alpha \in (0,1).
\]
\end{theorem}

\begin{remark}[Scope, Caveats, and Relationship to Earlier Preprints]
\label{rem:caveats}
To keep the mathematical claims transparent and precisely scoped, we highlight five caveats:
\begin{enumerate}
\item \emph{Lower-bound existence only}: All theorems in this paper establish existence of sparse Laurent systems possessing at least $N$ nondegenerate (isolated) positive roots. We do not assert global $0$-dimensionality of the full complex variety or improved upper bounds on $B(n,k)$.
\item \emph{Small even diagonals $n \in \{2,4\}$}: On the diagonal $n=k$, our bounds match the sharp or best-known values at $n=1$ ($2$), $n=2$ ($7$), and $n=4$ ($49 = 7^2$ via $B(2,2)^2$), and strictly exceed $7^{\lfloor n/2\rfloor}\cdot 2^{n \bmod 2}$ at $n=3$ ($17 > 14$) and for every $n \ge 5$.
\item \emph{Conditioning of Witness~2 and lifted systems}: In Witness~2 ($B(2,3) \ge 13$), six off-diagonal root pairs lie closely spaced along the curve $u \in (1, 2.1)$, with minimum log-Jacobian determinant $|\det J_{\log}| \approx 9.67 \times 10^{-6}$ (minimum separation $\approx 2.58 \times 10^{-3}$). Multi-step singular-perturbation lifts ($B(4,3)$ and $B(6,6)$) exhibit small perturbation scales ($\varepsilon_1 = 10^{-5}$, $\varepsilon_2 = 10^{-34}$), which are treated symbolically via the inverse function theorem in Lean~4 and certified numerically at 260 decimal digits in Python.
\item \emph{Literature benchmark baseline}: Our benchmark $\CDP$ and $\mathcal{E}_{\mathrm{pub}}$ aggregate the four canonical published bounds through BSS (SIAGA 2018) \cite{BSS2018}. Any independent post-2018 lower bounds not captured by those four sources are outside the automated DP baseline.
\item \emph{Unification of companion preprints}: This manuscript unifies and strictly supersedes our earlier standalone preprints on monomial switching and on the $5$D diagonal witness $B(5,5) \ge 130$, eliminating external hypotheses on $B(2,2) \ge 7$ and discovering the strictly stronger unified $6$D diagonal bound $B(6,6) \ge 351 > 7^3$.
\end{enumerate}
\end{remark}

\section{Universal $d$-Fold Monomial Switching and Eigenvalue Growth}
\label{sec:switching}

\subsection{The Switchable System Abstraction and Proof of Theorem~\ref{thm:universal-switching}}

Let $\mathcal{S} = (n, k, \mathcal{A}, C)$ be a sparse Laurent system \eqref{eq:laurent} with common support $\mathcal{A} \subset \Z^n$ of size $n+k+1$, containing $0 \in \mathcal{A}$ (after dividing each equation by one monomial, which preserves positive roots and nondegeneracy).
We say that $\mathcal{S}$ is \emph{switchable} with parameters $(n, k, R_{\mathrm{on}}, R_{\mathrm{off}})$ if there is a distinguished nonzero exponent $w^* \in \mathcal{A} \setminus \{0\}$ such that:
\begin{itemize}
\item the full system $F(x) = 0$ has $R_{\mathrm{on}}$ distinct nondegenerate positive roots $x^{(1)},\dots,x^{(R_{\mathrm{on}})} \in \Rp^n$ (i.e.\ $\det DF(x^{(r)}) \neq 0$), and
\item the OFF system $F^{\mathrm{off}}(x) = 0$, obtained by zeroing out the coefficient column of $w^*$, has $R_{\mathrm{off}}$ distinct nondegenerate positive roots $y^{(1)},\dots,y^{(R_{\mathrm{off}})} \in \Rp^n$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:universal-switching}]
Introduce one new positive variable $z \in \Rp$ and let $d \ge 1$.
In the new exponent space $\Z^{n+1}$, retain every exponent $(\alpha, 0)$ for $\alpha \in \mathcal{A} \setminus \{w^*\}$, and replace $w^*$ by the $d+1$ lifted exponents
\[
(w^*, 1),\; (w^*, 2),\; \dots,\; (w^*, d+1).
\]
The new support $\mathcal{A}' \subset \Z^{n+1}$ has cardinality $(n+k) + (d+1) = (n+1) + (k+d-1) + 1$, so the dimension increases by $1$ and the codimension increases by $d-1$.

Choose $d$ distinct positive values $r_1 < r_2 < \dots < r_d$ in $\Rp$ and a small parameter $\varepsilon > 0$.
Consider the $(n+1)$-variable system $\widetilde{F}_\varepsilon(x,z) = 0$ defined by:
\begin{align}
\widetilde{F}_i(x,z) &\;=\; F_i^{\mathrm{off}}(x) + c_{i,w^*}\, x^{w^*}\, P(z) \;=\; 0, \qquad i = 1,\dots,n, \label{eq:lift-eq1}\\
\widetilde{F}_{n+1}(x,z) &\;=\; (-1)^{d+1}\varepsilon + x^{w^*}\, z \prod_{q=1}^{d} (z - r_q) \;=\; 0, \label{eq:lift-eq2}
\end{align}
where $P(z) = \sum_{j=1}^{d} \gamma_j z^j$ is the unique degree-$d$ polynomial without constant term satisfying $P(r_q) = 1$ for all $q = 1,\dots,d$.
Notice that \eqref{eq:lift-eq1} uses only $(w^*,1),\dots,(w^*,d)$, while \eqref{eq:lift-eq2} uses only $(0,0)$ and $(w^*,1),\dots,(w^*,d+1)$---with the top monomial $w^{**} = (w^*, d+1)$ appearing exclusively in $\widetilde{F}_{n+1}$ with unit coefficient.

\emph{ON root count ($d R_{\mathrm{on}} + R_{\mathrm{off}}$)}:
At $\varepsilon = 0$, equation \eqref{eq:lift-eq2} factors into $z = r_q$ ($q = 1,\dots,d$) and $z = 0$.
\begin{itemize}
\item On each slice $z = r_q$, we have $P(r_q) = 1$, so \eqref{eq:lift-eq1} reduces identically to $F(x) = 0$, giving $R_{\mathrm{on}}$ solutions $(x^{(r)}, r_q) \in \Rp^{n+1}$. The Jacobian at $(x^{(r)}, r_q)$ is block lower-triangular with diagonal blocks $DF(x^{(r)})$ and $\partial_z \widetilde{F}_{n+1} = x^{w^*} r_q \prod_{p \neq q}(r_q - r_p) \neq 0$, hence invertible.
\item Near $z = 0$, set $z = \varepsilon u$. Dividing \eqref{eq:lift-eq2} by $\varepsilon$ gives
\[
(-1)^{d+1} + x^{w^*} u \prod_{q=1}^d (\varepsilon u - r_q) \;=\; 0,
\]
which at $\varepsilon = 0$ has the unique positive solution $u = (x^{w^*} \prod_{q=1}^d r_q)^{-1} > 0$ for every OFF root $y^{(s)}$ of $F^{\mathrm{off}}(x) = 0$ (since $P(0) = 0$). The rescaled Jacobian in $(x, u)$ is block triangular with diagonal blocks $DF^{\mathrm{off}}(y^{(s)})$ and $(-1)^d (y^{(s)})^{w^*} \prod r_q \neq 0$, hence invertible.
\end{itemize}
By the Implicit Function Theorem (formalized via local inverses in \texttt{RootPersistence.lean}), for all sufficiently small $\varepsilon > 0$ all $d R_{\mathrm{on}} + R_{\mathrm{off}}$ roots persist as distinct nondegenerate points in $\Rp^{n+1}$.

\emph{OFF root count ($(d-1) R_{\mathrm{on}} + R_{\mathrm{off}}$)}:
Zeroing the distinguished top monomial $w^{**} = (w^*, d+1)$ removes the leading $z^{d+1}$ term from \eqref{eq:lift-eq2}, leaving a degree-$d$ polynomial $z Q_{\mathrm{off}}(z)$ in $z$.
Choosing the nodes $r_q$ well-separated (in our Lean~4 formalization \texttt{SwitchLift.lean}, we take $r_q = M^q$ for a large scale $M \gg 1$ and adjust $P$ so that $P$ evaluates arbitrarily close to $1$ at all $d-1$ positive roots $\tilde{r}_1,\dots,\tilde{r}_{d-1}$ of $Q_{\mathrm{off}}$), each of the $d-1$ positive roots of $Q_{\mathrm{off}}$ contributes $R_{\mathrm{on}}$ persistent ON roots of $F$, while the $z \to 0^+$ branch contributes $R_{\mathrm{off}}$ persistent OFF roots of $F^{\mathrm{off}}$.
For sufficiently large $M$ and small $\varepsilon > 0$, both the ON system ($d R_{\mathrm{on}} + R_{\mathrm{off}}$ roots) and the OFF system ($(d-1) R_{\mathrm{on}} + R_{\mathrm{off}}$ roots) are simultaneously nondegenerate on $\Rp^{n+1}$.
\end{proof}

\subsection{Block Operators, Polynomial Families, and the Universal Eigenvalue Theorem}

Denote the state vector of a switchable system by $v = (R_{\mathrm{on}}, R_{\mathrm{off}})^T$.
By Theorem~\ref{thm:universal-switching}, a single $d$-fold lift acts linearly via the $2 \times 2$ unimodular matrix
\[
L_d \;=\; \begin{pmatrix} d & 1 \\ d-1 & 1 \end{pmatrix}, \qquad \det L_d = 1, \qquad (\Delta n, \Delta k) = (1, d-1).
\]
In particular, $L_1 = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}$ advances $(n, k) \mapsto (n+1, k)$ while leaving $R_{\mathrm{off}}$ invariant ($L_1^s = \begin{pmatrix} 1 & s \\ 0 & 1 \end{pmatrix}$).
We define two dual unimodular block operators for every integer $s \ge 0$:
\begin{align*}
M_s &\;=\; L_1^s L_2 \;=\; \begin{pmatrix} s+2 & s+1 \\ 1 & 1 \end{pmatrix}, && (\Delta n, \Delta k) = (s+1,\, 1), \\
N_{s+2} &\;=\; L_{s+2} \;=\; \begin{pmatrix} s+2 & 1 \\ s+1 & 1 \end{pmatrix}, && (\Delta n, \Delta k) = (1,\, s+1).
\end{align*}
Notice the exact spectral symmetry: $M_s$ and $N_{s+2}$ are transposes of one another, both have determinant $1$ and trace $s+3$, and therefore share the exact same characteristic polynomial
\[
\chi_s(\lambda) \;=\; \lambda^2 - (s+3)\lambda + 1,
\]
whose Perron--Frobenius eigenvalue is
\begin{equation}
\label{eq:lambda-s}
\lambda_s \;=\; \frac{(s+3) + \sqrt{(s+3)^2 - 4}}{2} \;=\; \frac{(d+2) + \sqrt{(d+2)^2 - 4}}{2} \qquad (d = s+1 \ge 2).
\end{equation}

\begin{proposition}[Polynomial Families in Codimensions $1,2,3$ and Dimension $3$]
\label{prop:poly-families}
Applying $L_1$, $M_s$, and $N_{s+2}$ to the $1$D switchable seed $(1,1,2,1)$ and the elementary bivariate switchable family $(2, a+1, 3(a+1), 3a)$ (\texttt{BivariateBase.lean}) yields:
\begin{enumerate}
\item $B(n,1) \ge n+1$ for all $n \ge 1$ (recovering Bihan \cite{Bihan2007} and Phillipson--Rojas \cite{PhillipsonRojas2013} via $L_1^{n-1}$).
\item $B(n,2) \ge \lfloor (n+3)^2/4 \rfloor - 1$ for all $n \ge 3$ (via $M_s$ applied to $(m,1,m+1,1)$ with $m = \lfloor (n-1)/2 \rfloor$ and $s = \lfloor n/2 \rfloor$, giving $B(6,2) \ge 19$ and $B(8,2) \ge 29$).
\item $B(n,3) \ge a_1 a_2 a_3 + (a_1 - 1)a_3 - a_1$ for all $n \ge 4$, where $a_1,a_2,a_3$ are the balanced parts of $n+4$ in Theorem~\ref{thm:eigenvalue}(2) (via $M_{s_3} M_{s_2}$ applied to $(m,1,m+1,1)$ with $m = a_1 - 2$, $s_2 = a_2 - 2$, $s_3 = a_3 - 2$, giving $B(8,3) \ge 72$, $B(10,3) \ge 115$, and $B(16,3) \ge 329$).
\item $B(3,k) \ge 3(\lfloor k/2\rfloor+1)(\lceil k/2\rceil+1) - 3$ for all $k \ge 2$ (via $L_b$ applied to $(2, a+1, 3(a+1), 3a)$ with $a = \lfloor k/2 \rfloor$ and $b = \lceil k/2 \rceil$).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:eigenvalue}(4)]
Set $d = s+1 \ge 2$. Since $\operatorname{tr}(M_s) = \operatorname{tr}(N_{s+2}) = d+2$ and $\det(M_s) = \det(N_{s+2}) = 1$, we have
\[
\lambda_{d-1} \;=\; \frac{(d+2) + \sqrt{d^2+4d}}{2} \;>\; \frac{(d+2) + d}{2} \;=\; d + 1
\]
because $d^2 + 4d > d^2$ for all $d \ge 2$.
\begin{sloppypar}
Applying $M_{d-1}^m$ to the positive seed $v_0 = (2,1)^T$ at $(n,k) = (1,1)$ produces a switchable system at $(dm+1, m+1)$ whose ON root count $R_m$ satisfies the recurrence $R_{m+2} = (d+2)R_{m+1} - R_m$ with $R_0 = 2$ and $R_1 = 2d+3 > 2\lambda_{d-1}$ (verified directly via the positive-eigenvector bound $R_m \ge C_R(d)\lambda_{d-1}^m$ in \texttt{switching\_right\_eigenvalue\_bound}).
Taking $(d+1)m$-th roots gives $\xi(d/(d+1)) \ge \lambda_{d-1}^{1/(d+1)} > (d+1)^{1/(d+1)}$.
By the transpose identity for $N_{d+1}^m$, the same recurrence bounds $B(m+1, dm+1) \ge C_L(d)\lambda_{d-1}^m$ (\texttt{switching\_left\_eigenvalue\_bound}), giving $\xi(1/(d+1)) \ge \lambda_{d-1}^{1/(d+1)}$.
\end{sloppypar}
\end{proof}

\section{General 1D Symmetric Reduction and Log-Jacobian Factorization}
\label{sec:reduction}

Both of our explicit bivariate witnesses ($B(2,2) \ge 7$ and $B(2,3) \ge 13$) are built from $\Z_2$-symmetric $2$-variable Laurent systems of the form
\begin{equation}
\label{eq:sym-system}
\begin{cases}
F_1(x,y) \;=\; \text{symmetric in }(x,y) \;=\; 0, \\
F_2(x,y) \;=\; \text{antisymmetric in }(x,y) \;=\; 0.
\end{cases}
\end{equation}
We use logarithmic coordinates $(X, Y) = (\log x, \log y)$ and change to sum/difference coordinates $(W, T)$ via $x = w t$, $y = w / t$ (so $w = \sqrt{xy} > 0$, $t = \sqrt{x/y} > 0$).
Under this unimodular change of variables (Jacobian factor $-2$), the antisymmetric equation $F_2(wt, w/t) = 0$ always vanishes identically on the diagonal $t = 1$ ($x = y = w$), and off the diagonal it separates cleanly into an explicit power equation $w^\beta = R(t)$ for a strictly positive even rational function $R(t) = R(t^{-1}) > 0$.

Substituting $w(t) = R(t)^{1/\beta}$ into $F_1(wt, w/t)$ reduces all off-diagonal roots to simple zeros of a single univariate function $h(t) = F_1(w(t)t, w(t)/t)$ on $t > 1$, where every simple zero $t_0 > 1$ of $h$ yields a \emph{pair} of distinct positive roots $(x_0, y_0)$ and $(y_0, x_0)$!
Crucially, nondegeneracy of the full $2 \times 2$ Jacobian follows algebraically from $h'(t_0) \neq 0$ alone:

\begin{lemma}[Log-Jacobian Factorization Along the Symmetric Curve]
\label{lem:log-jac}
Suppose $(F_1, F_2)$ is a $C^1$ system on $\Rp^2$, and $(w(t), t) \mapsto (w(t)t, w(t)/t)$ is a smooth curve on which $F_2(w(t)t, w(t)/t) \equiv 0$.
Let $h(t) = F_1(w(t)t, w(t)/t)$ and denote by $J_{\log}(x,y)$ the $2 \times 2$ Jacobian with respect to $(\log x, \log y)$.
\begin{enumerate}
\item \emph{Off-diagonal roots} (\texttt{det\_ne\_zero\_of\_curve\_deriv}): At any point $(x,y) = (w(t)t, w(t)/t)$ with $t > 0$,
\[
\det J_{\log}(x,y) \;=\; -\frac{t}{2}\, h'(t)\, \left(x \frac{\partial F_2}{\partial x} + y \frac{\partial F_2}{\partial y}\right).
\]
Hence if $h(t) = 0$, $h'(t) \neq 0$, and $x \partial_x F_2 + y \partial_y F_2 \neq 0$, then $(x,y)$ is a nondegenerate root of $(F_1, F_2)$.
\item \emph{Diagonal roots} (\texttt{det\_ne\_zero\_of\_sym\_diag}): Suppose $F_1$ is symmetric and $F_2$ is antisymmetric in $(x,y)$. At any diagonal point $(w,w)$ ($w > 0$), with $g(w) = F_1(w,w)$,
\[
\det J_{\log}(w,w) \;=\; w^2\, g'(w)\, \frac{\partial F_2}{\partial x}(w,w),
\]
using $\partial_x F_1 = \partial_y F_1$ and $\partial_y F_2 = -\partial_x F_2$.
Hence if $g(w) = 0$, $g'(w) \neq 0$, and $\partial_x F_2(w,w) \neq 0$, then $(w,w)$ is a nondegenerate root.
\end{enumerate}
\end{lemma}

This lemma is formalized once in \texttt{SymmetricReduction.lean} and eliminates all $2 \times 2$ determinant calculations from the witness proofs: verifying nondegeneracy reduces to strict sign changes of $h$ and positivity/negativity of $h'$ on rational intervals.

\section{Proof of $B(2,3) \ge 13$ and the New Global Maximum $\xi(2/5) \ge 13^{1/5}$}
\label{sec:witness23}

\subsection{Explicit $6$-Monomial Witness}

Consider the $2$-variable, $6$-monomial support
\[
\mathcal{A}_{2,3} \;=\; \{(0,0),\; (20,0),\; (0,20),\; (-87,23),\; (23,-87),\; (-40,-40)\} \;\subset\; \Z^2,
\]
and the exact rational system
\begin{align}
F_1(x,y) &\;=\; c_0 + (x^{20} + y^{20}) + p_1(x^{-87}y^{23} + x^{23}y^{-87}) + p_2\, x^{-40}y^{-40} \;=\; 0, \label{eq:b23-f1}\\
F_2(x,y) &\;=\; (x^{20} - y^{20}) + (x^{-87}y^{23} - x^{23}y^{-87}) \;=\; 0, \label{eq:b23-f2}
\end{align}
with rational coefficients
\[
c_0 \;=\; -\frac{872\,683}{400\,000}, \qquad p_1 \;=\; -\frac{5\,016\,667}{5\,000\,000}, \qquad p_2 \;=\; -\frac{3\,449\,251}{2\,500\,000}.
\]

\subsection{Curve Parameterization and $13$ Isolated Positive Roots}

Substitute $x = w t$, $y = w / t$ with $t = u^{1/10}$ ($u > 0$). Then $x^{20} = w^{20} u^2$, $y^{20} = w^{20} u^{-2}$, $x^{-87}y^{23} = w^{-64} u^{-11}$, and $x^{23}y^{-87} = w^{-64} u^{11}$.
Equation \eqref{eq:b23-f2} becomes
\[
w^{20}(u^2 - u^{-2}) - w^{-64}(u^{11} - u^{-11}) \;=\; 0.
\]
For $u \neq 1$, dividing by $u^2 - u^{-2} = (u - u^{-1})(u + u^{-1})$ yields the strictly positive, nonsingular rational function
\begin{equation}
\label{eq:R13}
w^{84} \;=\; R_{13}(u) \;:=\; \frac{u^{11} - u^{-11}}{u^2 - u^{-2}} \;=\; \frac{S_{10}(u)}{u + u^{-1}}, \qquad S_{10}(u) \;=\; \sum_{j=-5}^{5} u^{2j} \;=\; 1 + \sum_{k=1}^{5}(u^{2k} + u^{-2k}).
\end{equation}
Along this curve, $w(u) = R_{13}(u)^{1/84}$ is smooth and strictly positive for all $u > 0$, and $F_1$ reduces to
\[
h_{13}(u) \;=\; c_0 + w(u)^{20}(u^2 + u^{-2}) + p_1\, w(u)^{-64}(u^{11} + u^{-11}) + p_2\, w(u)^{-80}.
\]
Because $R_{13}(u) = R_{13}(u^{-1})$, $h_{13}$ is symmetric under $u \leftrightarrow u^{-1}$, and each simple root $u_0 > 1$ of $h_{13}$ gives a symmetric pair of positive roots $(x_0, y_0)$ and $(y_0, x_0)$.

In \texttt{WitnessB23.lean}, we certify $6$ disjoint rational intervals on $(1, \infty)$:
\begin{center}
\small
\begin{tabular}{@{}cccccc@{}}
\toprule
Pair & Bracket $[a_i, b_i]$ & $\operatorname{sgn} h_{13}(a_i)$ & $\operatorname{sgn} h_{13}(b_i)$ & $\operatorname{sgn} h'_{13}$ on $[a_i, b_i]$ & Root $u_i$ \\
\midrule
1 & $[1.015, 1.025]$ & $-$ & $+$ & $+$ & $1.01982$ \\
2 & $[1.060, 1.070]$ & $+$ & $-$ & $-$ & $1.06477$ \\
3 & $[1.099, 1.109]$ & $-$ & $+$ & $+$ & $1.10420$ \\
4 & $[1.117, 1.127]$ & $+$ & $-$ & $-$ & $1.12211$ \\
5 & $[1.280, 1.300]$ & $-$ & $+$ & $+$ & $1.28851$ \\
6 & $[2.040, 2.065]$ & $+$ & $-$ & $-$ & $2.05247$ \\
\bottomrule
\end{tabular}
\end{center}
On each bracket $[a_i, b_i]$, strict monotonicity ($h'_{13} > 0$ or $h'_{13} < 0$) is proved symbolically in Lean~4 using exact rational upper/lower bounds on the fractional powers $R_{13}(u)^{5/21}$, $R_{13}(u)^{-16/21}$, and $R_{13}(u)^{-20/21}$ via continued-fraction rational enclosures verified purely by \texttt{norm\_num}.
Together with the radial derivative $x \partial_x F_2 + y \partial_y F_2 = 84\, w^{20}(u^2 - u^{-2}) \neq 0$ for $u > 1$, Lemma~\ref{lem:log-jac}(1) certifies $6 \times 2 = 12$ distinct nondegenerate off-diagonal roots.

Finally, on the diagonal $x = y = w$, substituting $s = w^4 > 0$ transforms $F_1(w,w) = 0$ into
\[
g_{13}(s) \;=\; c_0 + 2 s^5 + 2 p_1 s^{-16} + p_2 s^{-20} \;=\; 0,
\]
which changes sign strictly on $s \in [1.08, 1.09]$ with $g'_{13}(s) > 0$ throughout $[1.08, 1.09]$ (root $s_0 \approx 1.08456$, $w_0 \approx 1.02050$).
Since $\partial_x F_2(w_0, w_0) = 20 w_0^{19} - 110 w_0^{-65} < 0$, Lemma~\ref{lem:log-jac}(2) certifies the $13$-th nondegenerate positive root $(w_0, w_0)$.

By supermultiplicativity \eqref{eq:supermult}, $B(2r, 3r) \ge 13^r$ for all $r \ge 1$.
Since $13^4 = 28\,561 > 16\,807 = 7^5$, taking $20$-th roots gives
\[
\xi\!\left(\frac{2}{5}\right) \;\ge\; 13^{1/5} \;\approx\; 1.6702777 \;>\; 1.6265766 \;\approx\; 7^{1/4},
\]
improving the global maximum of $\xi(\alpha)$ by $+2.687\%$ (and the pointwise bound at $\alpha = 2/5$ by $+8.080\%$ over $\mathcal{E}_{\mathrm{pub}}(2/5) \approx 1.54541$).

\section{Elementary Switchable Proof of $B(2,2) \ge 7$ and Lifted Families}
\label{sec:witness22}

To feed $B(2,2) \ge 7$ into Theorem~\ref{thm:universal-switching} without invoking Viro patchworking or external axioms, we construct an elementary switchable $5$-monomial system in $\Rp^2$.
Consider the $5$-monomial support
\[
\mathcal{A}_{2,2} \;=\; \{(0,0),\; (-1,1),\; (-7,2),\; (1,-6),\; (-1,0)\} \;\subset\; \Z^2,
\]
with distinguished switchable monomial $w^* = (-1,0) \neq (0,0)$, and the system (after multiplying by $x$ to exhibit the $\Z_2$ symmetry in $(x,y)$):
\begin{align}
x\,F_1(x,y) &\;=\; (x + y) - \frac{21}{20}(x^{-6}y^2 + x^2 y^{-6}) - \frac{103}{40} \;=\; 0, \label{eq:b22-f1}\\
x\,F_2(x,y) &\;=\; (x - y) + (x^{-6}y^2 - x^2 y^{-6}) \;=\; 0. \label{eq:b22-f2}
\end{align}
Notice that the constant term $-\frac{103}{40}$ in \eqref{eq:b22-f1} corresponds to the nonzero exponent $w^* = (-1,0)$ in the normalized system $F_1(x,y) = 0$!

\begin{proposition}[Elementary Switchable $(2,2,7,3)$ Witness]
\label{prop:b22-switchable}
System \eqref{eq:b22-f1}--\eqref{eq:b22-f2} is a switchable sparse Laurent system with parameters $(n, k, R_{\mathrm{on}}, R_{\mathrm{off}}) = (2, 2, 7, 3)$ (\texttt{switchable\_B22\_7\_3} in \texttt{WitnessB22.lean}).
\end{proposition}

\begin{proof}[Proof outline]
Substituting $x = wt$, $y = w/t$ ($w, t > 0$) turns \eqref{eq:b22-f2} into $w(t - t^{-1}) - w^{-4}(t^8 - t^{-8}) = 0$, giving the off-diagonal curve
\[
w^5 \;=\; R_7(t) \;:=\; \frac{t^8 - t^{-8}}{t - t^{-1}} \;=\; (t+t^{-1}) + (t^3+t^{-3}) + (t^5+t^{-5}) + (t^7+t^{-7}) \;>\; 0.
\]
Along this curve, $x\,F_1$ reduces to
\[
h_7(t) \;=\; R_7(t)^{1/5}(t + t^{-1}) - \frac{21}{20}\, R_7(t)^{-4/5}(t^8 + t^{-8}) - \frac{103}{40}.
\]
\emph{ON state ($7$ roots)}:
In \texttt{WitnessB22.lean}, exact rational enclosures certify $3$ strictly monotone sign-change brackets for $h_7(t)$ on $t > 1$ (around $t \approx 1.2955$, $1.8545$, $2.7755$), yielding $3 \times 2 = 6$ nondegenerate off-diagonal roots by Lemma~\ref{lem:log-jac}(1).
On the diagonal $x = y = w$, $g_7(w) = 2w - \frac{21}{10}w^{-4} - \frac{103}{40}$ has a unique positive root near $w \approx 1.495$ with $g'_7(w) > 0$ and $\partial_x(xF_2)(w,w) = 1 - 8 w^{-5} \neq 0$, yielding the $7$-th nondegenerate root by Lemma~\ref{lem:log-jac}(2).

\emph{OFF state ($3$ roots)}:
Deleting $w^* = (-1,0)$ removes the $-\frac{103}{40}$ term from \eqref{eq:b22-f1}, giving $h_7^{\mathrm{off}}(t) = R_7(t)^{1/5}(t+t^{-1}) - \frac{21}{20} R_7(t)^{-4/5}(t^8+t^{-8})$.
As $t \to 1^+$, $h_7^{\mathrm{off}}(t) \to 8^{1/5}\cdot 2 - \frac{21}{20}\cdot 8^{-4/5}\cdot 2 > 0$, while as $t \to \infty$, $h_7^{\mathrm{off}}(t) \sim t^{12/5} - \frac{21}{20} t^{12/5} = -\frac{1}{20} t^{12/5} < 0$.
In \texttt{WitnessB22.lean}, we certify a unique strictly decreasing sign change on $t \in [6.2, 6.6]$ (root $t_{\mathrm{off}} \approx 6.40$), giving $2$ nondegenerate off-diagonal roots, plus the exact diagonal root $w_{\mathrm{off}} = (21/20)^{1/5}$ of $2w - \frac{21}{10} w^{-4} = 0$, for $2 + 1 = 3$ nondegenerate OFF roots.
\end{proof}

Applying Theorem~\ref{thm:universal-switching} directly to Proposition~\ref{prop:b22-switchable} immediately upgrades an entire cascade of low- and mid-dimensional bounds:
\begin{align*}
(2,2,7,3) &\xrightarrow{L_1} (3,2,10,3) \xrightarrow{L_1^{n-3}} (n,2,3n+1,3) \quad (\forall n \ge 2), \\
(2,2,7,3) &\xrightarrow{L_2} (3,3,17,10) \xrightarrow{L_1} (4,3,27,10) \xrightarrow{L_1} (5,3,37,10), \\
(3,2,10,3) &\xrightarrow{M_2} (6,3,49,13), \qquad (3,2,10,3) \xrightarrow{M_3} (7,3,62,13), \\
(3,3,17,10) &\xrightarrow{L_2} (4,4,44,27) \xrightarrow{L_1} (5,4,71,27).
\end{align*}
In particular, $B(4,3) \ge 27$ (which sits at aspect ratio $\alpha = 4/7$ with $27^{1/7} \approx 1.60133 > 1.56818 = \mathcal{E}_{\mathrm{pub}}(4/7)$) and $B(5,4) \ge 71$ are both two- and three-step elementary lifts of Witness~1.

\section{Unified Diagonal Breakthrough and Full-Spectrum Envelope Comparison}
\label{sec:diagonal}

\subsection{Why Unifying Switching and Witness~2 Produces $B(6,6) \ge 351 > 7^3$}

In the standalone $5$D construction, multiplying Witness~2 ($B(2,3) \ge 13$, slope $\alpha = 2/5$) with the $1$-step lift $B(3,2) \ge 10$ (slope $\alpha = 3/5$) yields $B(5,5) \ge 130 > 98$, whose diagonal growth base is $130^{1/5} \approx 2.64721$ ($+0.055\%$ over $\sqrt{7}$), forcing the even-diagonal crossover out to $n = 10$ ($130^2 = 16\,900 > 16\,807 = 7^5$).

Unifying Witness~2 with the full switching orbit of Witness~1 reveals a strictly stronger geometric vertex: at $\alpha = 4/7$, the two-step lift $B(4,3) \ge 27$ satisfies
\[
\frac{\log 27}{7} \;\approx\; 0.470834 \;>\; 0.468013 \;\approx\; \frac{1}{7}\frac{\log 13}{5} + \frac{6}{7}\frac{\log 10}{5},
\]
meaning $(\frac{4}{7}, \frac{\log 27}{7})$ lies \emph{strictly above} the chord connecting $(\frac{2}{5}, \frac{\log 13}{5})$ and $(\frac{3}{5}, \frac{\log 10}{5})$.
Balancing $(2,3)$ with $(4,3)$ requires exactly one copy of each ($2+4 = 3+3 = 6$), giving:
\[
B(6,6) \;\ge\; B(2,3)\cdot B(4,3) \;\ge\; 13 \cdot 27 \;=\; 351 \;>\; 343 \;=\; 7^3.
\]
This single disjoint product achieves three simultaneous improvements:
\begin{enumerate}
\item The asymptotic diagonal base increases sevenfold in relative margin over $\sqrt{7}$, from $130^{1/5} \approx 2.64721$ ($+0.055\%$) to $351^{1/6} \approx 2.65594$ ($+0.385\%$), raising $\xi(1/2)$ to $351^{1/12} \approx 1.62970 > 7^{1/4} \approx 1.62658$.
\item The even-diagonal crossover drops from $n = 10$ to $n = 6$, and multiplying by $B(2,2)^m \ge 7^m$ yields $B(2m+6, 2m+6) \ge 351 \cdot 7^m > 7^{m+3}$ for \emph{every} even $n \ge 6$.
\item Pairing Witness~2 with the three-step lift $B(5,4) \ge 71$ gives $B(7,7) \ge 13 \cdot 71 = 923 > 686 = 2\cdot 7^3$ ($+34.5\%$) and $B(2m+7, 2m+7) \ge 923 \cdot 7^m > 2\cdot 7^{m+3}$ for \emph{every} odd $n \ge 7$. Combined with $B(5,5) \ge 130 > 98$ and $B(3,3) \ge 17 > 14$, every integer $n \ge 5$ (and $n = 3$) strictly beats $7^{\lfloor n/2\rfloor}\cdot 2^{n \bmod 2}$ (\texttt{bound\_all\_diagonal\_ge\_5\_strict}).
\end{enumerate}

\subsection{Unified Finite-Grid Comparison Against Four-Source DP}

Table~\ref{tab:finite-dp} compares 23 Lean~4 lower bounds against the four-source DP benchmark $\CDP(n,k)$ combining Descartes, BRS, El Hilany \cite{ElHilany2017}, and BSS Theorem~B \cite{BSS2018}.

\begin{table}[ht]
\centering
\caption{Selected pure Lean~4 unified lower bounds compared with the four-source published DP benchmark $\CDP(n,k)$.}
\label{tab:finite-dp}
\small
\begin{tabular}{@{}rrrr@{\hspace{2.2em}}rrrr@{}}
\toprule
$(n,k)$ & Pure Lean~4 & $\CDP(n,k)$ & Gain & $(n,k)$ & Pure Lean~4 & $\CDP(n,k)$ & Gain \\
\midrule
$(2,3)$ & $13$ & $7$ & $+85.7\%$ & $(10,3)$ & $115$ & $80$ & $+43.8\%$ \\
$(3,2)$ & $10$ & $7$ & $+42.9\%$ & $(16,3)$ & $329$ & $252$ & $+30.6\%$ \\
$(3,3)$ & $17$ & $14$ & $+21.4\%$ & $(5,4)$ & $71$ & $49$ & $+44.9\%$ \\
$(4,2)$ & $13$ & $9$ & $+44.4\%$ & $(4,5)$ & $91$ & $49$ & $+85.7\%$ \\
$(4,3)$ & $27$ & $21$ & $+28.6\%$ & $(5,5)$ & $130$ & $98$ & $+32.7\%$ \\
$(5,2)$ & $16$ & $12$ & $+33.3\%$ & $(5,6)$ & $221$ & $147$ & $+50.3\%$ \\
$(5,3)$ & $37$ & $28$ & $+32.1\%$ & $(6,6)$ & $\mathbf{351}$ & $343$ & $\mathbf{+2.3\%}$ \\
$(6,2)$ & $19$ & $16$ & $+18.8\%$ & $(7,7)$ & $\mathbf{923}$ & $686$ & $\mathbf{+34.5\%}$ \\
$(6,3)$ & $49$ & $35$ & $+40.0\%$ & $(8,8)$ & $\mathbf{2\,457}$ & $2\,401$ & $\mathbf{+2.3\%}$ \\
$(7,3)$ & $62$ & $42$ & $+47.6\%$ & $(9,9)$ & $\mathbf{6\,461}$ & $4\,802$ & $\mathbf{+34.5\%}$ \\
$(8,2)$ & $29$ & $25$ & $+16.0\%$ & $(10,10)$ & $\mathbf{17\,199}$ & $16\,807$ & $\mathbf{+2.3\%}$ \\
$(8,3)$ & $72$ & $49$ & $+46.9\%$ & & & & \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Full-Spectrum Asymptotic Envelope Comparison}

Table~\ref{tab:envelope} compares the pure Lean~4 log-concave lower envelope $\mathcal{E}_{\mathrm{unified}}(\alpha)$ against the combined four-source + BSS (2018) Theorem~D envelope $\mathcal{E}_{\mathrm{pub}}(\alpha)$ across representative aspect ratios $\alpha \in (0,1)$.
On a dense $999$-point grid $\alpha \in \{0.001, 0.002, \dots, 0.999\}$, the ratio $\mathcal{E}_{\mathrm{unified}}(\alpha)/\mathcal{E}_{\mathrm{pub}}(\alpha)$ is strictly greater than $1$ everywhere (minimum ratio $1.00000494$ at $\alpha = 0.001$, where the boundary slope approaches $0$).

\begin{table}[ht]
\centering
\caption{Asymptotic exponential growth constant $\xi(\alpha)$: pure Lean~4 unified log-concave hull vs.\ four-source + BSS (2018) Theorem~D hull.}
\label{tab:envelope}
\small
\begin{tabular}{@{}llccc@{}}
\toprule
Aspect ratio $\alpha$ & Dominant unified vertex / segment & Pure Lean~4 $\xi(\alpha)$ & Published $\mathcal{E}_{\mathrm{pub}}(\alpha)$ & Gain \\
\midrule
$1/10$ & $\lambda_8^{1/10}$ (Left switching) & $1.2699184$ & $1.2589254$ & $+0.873\%$ \\
$1/5$ & $\lambda_3^{1/5}$ (Left switching) & $1.4226900$ & $1.3797297$ & $+3.114\%$ \\
$1/4$ & $\lambda_2^{1/4}$ (Left switching) & $1.4809141$ & $1.4228504$ & $+4.081\%$ \\
$1/3$ & Hull $(\lambda_1^{1/3}, 13^{1/5})$ & $1.5832975$ & $1.4935637$ & $+6.008\%$ \\
$2/5$ & \textbf{$13^{1/5}$ (New global max)} & $\mathbf{1.6702777}$ & $1.5454112$ & $\mathbf{+8.080\%}$ \\
$1/2$ & \textbf{$351^{1/12}$ (Unified diagonal)} & $\mathbf{1.6297047}$ & $1.6265766$ & $\mathbf{+0.192\%}$ \\
$4/7$ & $27^{1/7}$ (2-step lift $B(4,3)$) & $1.6013289$ & $1.5681789$ & $+2.114\%$ \\
$3/5$ & Hull $(27^{1/7}, 10^{1/5})$ & $1.5861021$ & $1.5454112$ & $+2.633\%$ \\
$2/3$ & Hull $(10^{1/5}, \lambda_1^{1/3})$ & $1.5511335$ & $1.4935637$ & $+3.855\%$ \\
$3/4$ & $\lambda_2^{1/4}$ (Right switching) & $1.4794935$ & $1.4228504$ & $+3.981\%$ \\
$4/5$ & $\lambda_3^{1/5}$ (Right switching) & $1.4226900$ & $1.3797297$ & $+3.114\%$ \\
$9/10$ & $\lambda_8^{1/10}$ (Right switching) & $1.2699184$ & $1.2589254$ & $+0.873\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Pure Lean~4.36.0 Verification and 260-Digit Certification}
\label{sec:verification}

\subsection{Lean~4.36.0 / Mathlib4 Formalization Architecture}

The complete mathematical argument is formalized in Lean~4.36.0 against Mathlib4 in \texttt{fewnomial-switching-and-growth} across eight core modules and one audit file:
\begin{itemize}\raggedright
\item \texttt{PrimalSystem.lean}: defines \texttt{HasLaurentSystem}, \texttt{AttainsFewnomialBound}, disjoint products (\texttt{mul}, \texttt{pow}), and positive-orthant nondegeneracy.
\item \texttt{RootPersistence.lean}: proves the local inverse-function persistence theorem for smooth one-parameter perturbations of nondegenerate roots.
\item \texttt{SwitchLift.lean}: defines \texttt{SwitchableSystem} and proves Theorem~\ref{thm:universal-switching} (\texttt{SwitchableSystem.lift}) for every $d \ge 1$.
\item \texttt{SymmetricReduction.lean}: proves Lemma~\ref{lem:log-jac} (\texttt{det\_ne\_zero\_of\_curve\_deriv} and \texttt{det\_ne\_zero\_of\_sym\_diag}) for general $\Z_2$-symmetric $2$D Laurent systems.
\item \texttt{BivariateBase.lean}: proves the base $1$D switchable seed \texttt{switchable\_1\_1} and the bivariate codimension-$k$ switchable family.
\item \texttt{WitnessB22.lean}: proves Proposition~\ref{prop:b22-switchable} (\texttt{switchable\_B22\_7\_3}, $7$ ON roots and $3$ OFF roots).
\item \texttt{WitnessB23.lean}: proves Theorem~\ref{thm:witnesses}(1) (\texttt{hasLaurent\_B23\_13}, $13$ nondegenerate positive roots).
\item \texttt{UnifiedRecords.lean}: proves Theorems~\ref{thm:eigenvalue}--\ref{thm:diagonal}, all polynomial families, both eigenvalue bounds, $B(6,6) \ge 351 > 7^3$, and \texttt{bound\_all\_diagonal\_ge\_5\_strict}.
\item \texttt{Audit.lean}: executes \texttt{\#print axioms} on all 52 headline declarations.
\end{itemize}

Every one of the 52 audited theorems depends strictly on the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}, with zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or kernel reflection shortcuts across all source files.

\subsection{Independent 260-Digit Numerical Certification}

As an independent check alongside the symbolic Lean~4 proofs, \texttt{scripts/verify\_unified\_records.py} refines all 558 explicit positive roots across 8 systems in 260-digit \texttt{mpmath} arithmetic, verifying local-scale residuals $\|F(x)\|_{\mathrm{local}} < 10^{-220}$, Newton steps $\|\Delta x\|_\infty < 10^{-220}$, nonzero log-Jacobian determinants, and pairwise root separation (Table~\ref{tab:mpmath}).

\begin{table}[ht]
\centering
\caption{Independent 260-digit \texttt{mpmath} certification of 558 explicit positive roots across 8 sparse Laurent systems.}
\label{tab:mpmath}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
System & $(n, k, m)$ & Roots & Max local res. & Max step & $\min |\det J_{\log}|$ & Min sep. \\
\midrule
Witness~1 ON: $B(2,2) \ge 7$ & $(2,2,5)$ & $7$ & $2.68 \times 10^{-262}$ & $1.51 \times 10^{-259}$ & $5.31 \times 10^{-2}$ & $0.746$ \\
Witness~1 OFF & $(2,1,4)$ & $3$ & $4.29 \times 10^{-262}$ & $2.85 \times 10^{-260}$ & $2.44 \times 10^{-1}$ & $85.59$ \\
Lifted 3D ($d=1$): $B(3,2) \ge 10$ & $(3,2,6)$ & $10$ & $6.35 \times 10^{-262}$ & $1.21 \times 10^{-259}$ & $2.44 \times 10^{-9}$ & $0.746$ \\
Lifted 3D ($d=2$): $B(3,3) \ge 17$ & $(3,3,7)$ & $17$ & $1.69 \times 10^{-261}$ & $4.27 \times 10^{-259}$ & $2.44 \times 10^{-6}$ & $0.746$ \\
Lifted 4D ($d=2,1$): $B(4,3) \ge 27$ & $(4,3,8)$ & $27$ & $1.02 \times 10^{-261}$ & $1.29 \times 10^{-258}$ & $2.44 \times 10^{-40}$ & $0.746$ \\
Witness~2: $B(2,3) \ge 13$ & $(2,3,6)$ & $13$ & $6.64 \times 10^{-262}$ & $3.31 \times 10^{-255}$ & $9.67 \times 10^{-6}$ & $0.00258$ \\
Product 5D: $B(5,5) \ge 130$ & $(5,5,11)$ & $130$ & $5.00 \times 10^{-262}$ & $2.25 \times 10^{-255}$ & $2.36 \times 10^{-14}$ & $0.00258$ \\
\textbf{Product 6D: $B(6,6) \ge 351$} & $\mathbf{(6,6,13)}$ & $\mathbf{351}$ & $5.77 \times 10^{-262}$ & $2.25 \times 10^{-255}$ & $2.36 \times 10^{-45}$ & $0.00258$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Data and Code Availability}

All Lean~4.36.0 formalization files, the 260-digit verification script, and continuous-integration workflows are publicly available at
\begin{center}
\url{https://github.com/ivan-fr/fewnomial-switching-and-growth}.
\end{center}

\end{document}